\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.72in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Practical numbers at a fixed shift and in squarefree sums},
  pdfauthor={Wren Aquila},pdfsubject={Practical numbers and additive number theory}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\newcommand{\dt}{\,\mathrm dt}
\DeclareMathOperator{\li}{li}
\title{Practical numbers at a fixed shift\\and in squarefree sums}
\author{Wren Aquila}
\date{13 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For every fixed odd integer \(h\), the number of primes \(p\le x\) for
which \(p-h\) is practical has order \(x/(\log x)^2\). The same order
holds for pairs of practical numbers \(n,n+h\) at every fixed nonzero
even shift. This proves the order of magnitude in Margenstern's
twin-practical conjecture. In both estimates a divisor near the square
root has a cofactor free of small primes, which bounds the number of
times a single integer can be counted. For pairs, an estimate of
Bettin and Chandee permits the two cofactors to be sifted together.
We also answer a question of Zhi-Wei Sun. Every integer \(N>1\) is
a practical number plus a positive squarefree number, with at least
\(\sqrt N/50\) representations for \(N\ge10^{12}\).
\end{abstract}

\section{Introduction}\label{sec:intro}
A positive integer \(d\) is \emph{practical} if each integer from \(1\)
to \(d\) is a sum of distinct positive divisors of \(d\). Write \(\B\)
for the practical numbers, including \(1\). For an integer \(h\) put
\[
 S_h(x)=\#\{p\le x:p\text{ prime},\ p-h\in\B\},\qquad
 T_h(x)=\#\{n\le x:n,n+h\in\B\}.
\]
Every practical number greater than \(1\) is even, so the natural shifts
are odd for \(S_h\) and even for \(T_h\).

\begin{theorem}\label{thm:prime}
For each fixed odd integer \(h\), as \(x\to\infty\),
\[
 S_h(x)-S_h(x/2)\asymp_h S_h(x)\asymp_h \frac{x}{(\log x)^2}.
\]
The proof gives a very small lower-bound constant and a
Siegel-ineffective threshold \(x_0(h)\).
\end{theorem}

\begin{theorem}\label{thm:pair}
For each fixed nonzero even integer \(h\), as \(x\to\infty\),
\[
 T_h(x)\asymp_h\frac{x}{(\log x)^2}.
\]
The lower bound already holds with both members in \((x/3,\,3x/4)\).
The proof by sifting both cofactors gives a very small lower-bound constant.
\end{theorem}

Pomerance and Weingartner proposed the order of \(S_h(x)\) and proved
both upper bounds, with lower exponents \(3.1648\) and \(9.5367\),
respectively \cite[Corollaries 1 and 3]{PW}. The strongest preceding
published lower bounds are due to Weingartner
\cite[Corollaries 4 and 5]{Weingartner},
\[
 S_h(x)\gg_h \frac{x}{(\log x)^{3.01712}}
 \quad(h\ \text{odd}),\qquad
 T_h(x)\gg_h \frac{x}{(\log x)^{8.32231}}
 \quad(h\ne0\ \text{even}).
\]
Guo and Weingartner predicted an asymptotic \(S_1(x)\sim Cx/(\log x)^2\)
with \(C>0\) \cite[p.~2]{Guo}. As recorded by Pomerance and Weingartner
\cite[\S1, before Theorem 3]{PW}, Margenstern's Conjecture~2 predicts
\(T_2(x)\sim c x/(\log x)^2\) with \(c>0\). Melfi gave an earlier
quantitative lower bound for \(T_2\) \cite[Theorem 1.1]{Melfi}.
For the shift \(2\) and assuming the generalized Riemann hypothesis for
all Dirichlet \(L\)-functions, Cui \cite[Theorem 1.1]{Cui} proved
\[
 T_2(x)=\mathfrak S_2\operatorname{Li}_2(x)-2\mathfrak D_2\operatorname{Li}_3(x)
 +o\bigl(x/(\log x)^3\bigr),\qquad
 \operatorname{Li}_j(x)=\int_2^x\frac{\mathrm dt}{(\log t)^j},
\]
where \(\mathfrak S_2=1.360\ldots\) and \(\mathfrak D_2=1.181\ldots\)
are given by absolutely convergent series. This is Margenstern's
asymptotic with \(c=\mathfrak S_2\), together with a second term.
Unconditionally, the existence of either limiting constant remains open.
Cui also proved an unconditional second-order formula for the number of
practical multiples of a fixed integer \cite[Theorem 1.2]{Cui}.

Pomerance and Weingartner counted primes \(p\) by a practical divisor
of \(p-h\) just below \(\sqrt x\) and used an upper bound for two
prime linear forms to remove large cofactor primes \cite[\S4]{PW}.
We first sift the cofactor to a fixed power of \(x\). It then has
only boundedly many prime factors, and a given \(p\) has boundedly
many admissible divisors. For practical pairs, Pomerance and
Weingartner counted solutions attached to two divisors and then
bounded repetitions \cite[\S7]{PW}. We select divisors \(a,b\) just
above \(\sqrt{x/|h|}\) such that \(|h|a\) and \(|h|b\) are practical.
The two divisibilities lead to
a single residue class for consecutive integers. Averaging its
nonzero Fourier coefficients over the divisors makes it possible to
sift both cofactors before counting distinct pairs.

For the additive question, let
\[
 R(N)=\#\{d\in\B: d<N,\ N-d\text{ is squarefree}\}.
\]
Here \(1\) is squarefree.
\begin{theorem}\label{thm:sun}
Every integer \(N>1\) satisfies \(R(N)\ge1\). For every \(N\ge10^{12}\)
one has \(R(N)\ge\sqrt N/50\). Both assertions are effective.
\end{theorem}

Sun asked for the first assertion in Question~2 of his 13 May 2020
MathOverflow post \cite{Sun}. On 28 July 2020 Weingartner answered
the title question there by citing the theorem that every sufficiently
large odd integer is a prime plus a practical number
\cite[Corollary 2]{PW}. Pomerance and Weingartner also verified this
for odd integers \(1<N\le2^{71}\) \cite[\S5.1]{PW}. In a comment of
2 April 2025 Melfi claimed Question~2 for the classes \(1,2,3\bmod4\),
taking the prime-plus-practical assertion for every odd integer as
his premise \cite{Sun}. His observation is that an odd prime \(p\)
and a practical \(d\) give the squarefree summand \(2p\) and the
practical summand \(2d\) upon doubling. For an odd target greater
than \(3\) the prime in such a representation is odd, since \(1\)
is the only odd practical number. Thus the cited work covers
odd integers in its computed and eventual ranges, and their doubles
through \(2^{72}\) and for all sufficiently large targets in
\(2\bmod4\). The small cases \(2=1+1\) and \(6=4+2\) are direct.
The analytic threshold in that work is unspecified.
Theorem~\ref{thm:sun} covers the intervening range and all multiples
of four. For every \(N>2\), Sun further conjectured that one can choose
the practical summand \(d\) so that \(d+2\) is also practical.

All three theorems are unconditional. Throughout, logarithms are
natural, \(\varphi\) is Euler's totient,
\(\sigma\) is the sum of the positive divisors and \(\tau\) is their
number. We use \(P^-(n)\) and \(P^+(n)\) for the least and largest
prime factors, with \(P^-(1)=\infty\) and \(P^+(1)=1\).

\section{Extending a practical divisor}\label{sec:criterion}
The Stewart--Sierpiński criterion \cite{Stewart,Sierpinski} says that
\(d=\prod_{i=1}^k p_i^{a_i}\), with \(p_1<\cdots<p_k\), is practical
precisely when
\begin{equation}\label{eq:criterion}
 p_i\le 1+\sigma\!\left(\prod_{j<i}p_j^{a_j}\right)
 \qquad (1\le i\le k).
\end{equation}
The empty product is \(1\). The condition follows by adjoining one
prime power at a time. Let \(S\) be the sum of the preceding divisors.
If they represent every integer in \([0,S]\), after adjoining \(p^a\) one
can form \(\sum_{j=0}^a p^j b_j\) with each \(0\le b_j\le S\).
When \(p\le S+1\) the resulting intervals meet and cover
\([0,S(1+p+\cdots+p^a)]\). If \(p>S+1\), all divisors using this
or a later prime exceed \(S+1\), so this integer is missed.

\begin{lemma}\label{lem:closure}
If \(d\) is practical and a prime \(q\) satisfies \(q\le\sigma(d)+1\),
then \(dq\) is practical. In particular \(dk\) is practical whenever
\(P^+(k)\le2d\), hence for every integer \(1\le k\le2d\).
\end{lemma}
\begin{proof}
If \(q\mid d\), its test in \eqref{eq:criterion} uses only the
prime powers preceding \(q\). Raising its exponent increases the
divisor sums at all later tests. If \(q\nmid d\) and it precedes a larger prime of
\(d\), then the test for the first such prime implies the test for
\(q\) with the same prefix. The remaining prefixes acquire a factor
\(q\). If \(q\) is last, its test is exactly the hypothesis.
For \(d>1\) the proper divisors represent \(d-1\), so
\(\sigma(d)-d\ge d-1\). Thus \(\sigma(d)+1\ge2d\), and adjoining
the factors of \(k\) successively gives the assertion. For \(d=1\)
we have \(\sigma(1)+1=2\), and \(1,2\) are both practical.
Repeated doubling also covers every \(k\) with \(P^+(k)\le2\).
\end{proof}

\section{Practical shifted primes}\label{sec:prime}
A marked prime is a prime \(p\) together with a divisor \(d\) of
\(\lvert p-H\rvert\). Keeping the mass of the allowed divisors
explicit also gives a bound when the shift varies.

\begin{proposition}\label{prop:prime}
There are absolute \(0<\epsilon<\eta<1/40\) and \(c>0\) with the
following property. Let \(x\) be sufficiently large, let \(H\) be an
integer with \(1\le |H|\le2x\), and let \(J\subset[x/4,2x]\) be an
interval of length at least \(x/5\). Take any set of integers
\[
 \D\subset(x^{1/2-2\eta},x^{1/2-\eta}],\qquad
 (d,H)=1,\quad 2\mid dH\quad(d\in\D).
\]
Put \(z=x^\epsilon\), \(F=\sum_{d\in\D}1/\varphi(d)\) and
\(K_H=|H|/\varphi(|H|)\). For each fixed \(A>0\), the number of
distinct primes \(p\in J,\ p\nmid H\), for which
\[
 |p-H|=dm,\qquad d\in\D,\quad m\ge1,\quad P^-(m)>z,\quad P^+(m)\le d
\]
is at least \(c xK_HF/(\log x)^2-O_A(x/(\log x)^A)\). The estimate
is uniform in \(H,J,\D\) relative to the displayed mass \(F\).
The error term from Bombieri--Vinogradov is Siegel-ineffective.
\end{proposition}

\subsection{Sifting a cofactor}
At fixed \(d\in\D\) start with the primes \(p\in J,\ p\nmid H\)
for which \(|p-H|=dm\). A prime divisor of \(H\) cannot divide \(m\).
For squarefree \(e\) composed of primes at most \(z\) coprime to \(H\),
the condition \(e\mid m\) picks out the one reduced class
\(p\equiv H\pmod{de}\), for either sign of \(p-H\). Its model count
is \(X_dg_d(e)\), where
\[
 X_d=\frac{1}{\varphi(d)}\int_J\frac{\dt}{\log t},
 \qquad g_d(e)=\frac{\varphi(d)}{\varphi(de)} .
\]
On squarefree arguments \(g_d\) is multiplicative. At a prime \(q\nmid H\)
it equals \(1/q\) if \(q\mid d\) and \(1/(q-1)\) otherwise. Put
\(g_d(q)=0\) for \(q\mid H\). If \(2\mid H\), the prime \(2\) is
omitted. If \(H\) is odd, admissibility gives \(2\mid d\) and
\(g_d(2)=1/2\).

At odd primes the least possible survival factor is \(1-1/(q-1)\).
Dividing by \(1-1/q\) gives \(1-1/(q-1)^2\). Omitting an odd
\(q\mid H\) gains \((q-1)/(q-2)\ge q/(q-1)\) over the baseline. The
product of \(q/(q-1)\) over \(q\mid H,\ q>z\) is \(1+o(1)\)
uniformly, since its logarithm is \(O(\log(2x)/(z-1))\).
The factor at \(2\) costs at most an absolute constant, including
its contribution to \(K_H\) for even \(H\). Mertens' estimate gives
\begin{equation}\label{eq:prime-product}
 V_d(z):=\prod_{q\le z}(1-g_d(q))\gg\frac{K_H}{\log z}.
\end{equation}
On every interval \(3/2\le w\le v\le z\) the inverse product for
\(w<q\le v\) is at most \((1+C/\log w)\log v/\log w\). Indeed
\(g_d(q)\le1/q+O(q^{-2})\) for odd \(q\), and Mertens' product has
relative error \(O(1/\log w)\) on these intervals. The small-prime
survival factors are bounded below uniformly. The constants here
are independent of \(\eta,\epsilon\).

Choose a fixed absolute \(s\) so that the relative error in the
fundamental lemma of sieve theory \cite[Theorem 18.11(a)]{Kouk} is at
most \(1/2\). Take \(\epsilon=\eta/(2s)\). The level \(z^s=x^{\eta/2}\)
keeps \(de\le Q=x^{1/2-\eta/2}\). Let \(E(k)\) be the maximum of
\(\lvert\pi(y,k,a)-\li(y)/\varphi(k)\rvert\) over \(2\le y\le2x\)
and reduced residues \(a\bmod k\), where \(\pi(y,k,a)\) counts primes
in that class up to \(y\). Removing \(p\mid H\) costs at most
\(\omega(|H|)\) primes per progression, where \(\omega\) counts
distinct prime factors. The absolute remainders sum to
\begin{equation}\label{eq:bv}
 \ll\sum_{k\le Q}\tau(k)(E(k)+1+\omega(|H|))
 \ll_{A,\eta}x(\log x)^{-A}.
\end{equation}
There are at most \(\tau(k)\) ways to have \(de=k\).
Bombieri--Vinogradov \cite[Theorem 18.9]{Kouk} gives any fixed
logarithmic saving for \(\sum_{k\le Q}E(k)\). Also
\(E(k)\ll x/\varphi(k)\) by counting all integers in one class, so
\[
 \sum_{k\le Q}\tau(k)^2 E(k)
 \ll x\sum_{k\le Q}\frac{\tau(k)^3}{k}\ll x(\log x)^{O(1)} .
\]
Here \(k/\varphi(k)\le\tau(k)\), and the last bound follows from
the Euler product for the divisor moment. Cauchy--Schwarz between
these two estimates handles \(\tau(k)E(k)\). The remaining terms of
\eqref{eq:bv} cost \(O(Q\log^2 x)\). The fundamental lemma and
\eqref{eq:prime-product} now give at least
\begin{equation}\label{eq:marked-prime}
 \frac{c_0xK_HF}{\epsilon(\log x)^2}
           -O_{A,\eta}\bigl(x(\log x)^{-A}\bigr)
\end{equation}
marked pairs with \(P^-(m)>z\), for an absolute \(c_0>0\).

\subsection{Discarding large prime factors}
If \(\ell=P^+(m)>d\), write \(m=t\ell\). Then \(P^-(t)>z\),
\((dt,H)=1\) and \(t\le4x/d^2\le4x^{4\eta}\). The two primes
are \(\ell\) and \(H\pm dt\ell\). In every nonempty case
\(U=4x/(dt)\ge\ell>d>x^u\), with \(u=1/2-2\eta>u_0=9/20\).
Write \(K_{\rm PW}\) for the constant in the two-prime upper bound
\cite[Lemma 1 and (13)]{PW}, where (13) uses the reflected form.
For either sign the count is at most
\[
 K_{\rm PW}\frac{dt|H|}{\varphi(dt|H|)}\frac{U}{(\log U)^2}
 \le \frac{4K_{\rm PW}}{u^2}
        \frac{xK_H}{\varphi(d)\varphi(t)(\log x)^2}.
\]
The coefficient can be replaced by \(4K_{\rm PW}/u_0^2\), independent
of \(\eta,\epsilon,s\) and \(H\). The same arithmetic factor for either
slope follows from the local sieve for the two forms. At a prime
coprime to \(dtH\) they exclude two classes, and at a divisor of \(dtH\)
they exclude one.

The reciprocal sum over the possible \(t\) satisfies
\[
 \sum_{\substack{t\le4x^{4\eta}\\P^-(t)>z}}\frac1{\varphi(t)}
 \ \le\prod_{z<q\le4x^{4\eta}}\left(1+\frac{q}{(q-1)^2}\right)
 \ll 1+4\eta/\epsilon
\]
by Mertens' product estimate. The term \(t=1\) contributes \(1\).
After summing over both signs and \(d\), the loss is at most
\(C_1(\epsilon+4\eta)xK_HF/(\epsilon(\log x)^2)\) for an absolute
\(C_1\). Since \(s\) is already fixed and \(\epsilon=\eta/(2s)\),
we can choose an absolute \(\eta>0\) with
\(C_1(\epsilon+4\eta)<c_0/2\).

For fixed \(p\), every surviving \(m\) divides the part of
\(|p-H|\le4x\) supported on primes exceeding \(z\). This part
has at most \(\log(4x)/\log z\le2/\epsilon\) prime factors with
multiplicity, hence at most \(2^{2/\epsilon}\) divisors. Each \(m\)
determines \(d\). Dividing the remaining marked count by
\(2^{2/\epsilon}\) proves Proposition~\ref{prop:prime}.

\subsection{The dependence on the shift}\label{sec:uniform}
For an odd \(H\) let \(\D\) consist of the practical integers in the
band coprime to \(H\). They are even once \(x\) is large. Lemma 5 of Pomerance and
Weingartner \cite{PW}, applied with \(p_0=2\), supplies
\[
 \gg \frac{T}{\log T\,\log(2|H|)\,\log_2 |H|}
\]
such integers in \((T/2,T]\) when that dyadic interval is in the band
and \(T\ge C\log^5(2|H|)\). Here \(\log_2 v=1\) for \(1\le v\le e^e\)
and \(\log_2 v=\log\log v\) thereafter. There are \(\gg\eta\log x\)
complete disjoint dyadic intervals in the band. Their endpoints meet
the condition uniformly for \(|H|\le2x\) at large \(x\). Using
\(1/\varphi(d)\ge1/T\) on each interval gives
\[
          F\gg\frac{\eta}{\log(2|H|)\,\log_2 |H|}.
\]
Thus uniformity in a moving shift is relative to \(F\). The practical
divisor supply furnished by this lemma incurs the displayed
shift-dependent loss.

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
For fixed odd \(H=h\) we have \(F\gg_h1\). Take \(J=(x/2,x]\)
and \(A=4\) in Proposition~\ref{prop:prime}. For \(x\) large,
\(p-h>0\) throughout \(J\). Lemma~\ref{lem:closure} makes each
\(p-h=dm\) practical, since \(P^+(m)\le d\). Removing the marks
contributes the factor \(2^{-2/\epsilon}=2^{-4s/\eta}\) to the
lower-bound constant for distinct primes. The Bombieri--Vinogradov
estimate in \eqref{eq:bv} makes the threshold \(x_0(h)\) for absorbing
the error into the main term Siegel-ineffective. The upper bound is
\cite[Corollary 1]{PW}.
\end{proof}

\section{Sifting the cofactors of consecutive integers}\label{sec:bilinear}
Set \(\delta=10^{-5}\), let \(X\) tend to infinity, and write
\[
 I=(X^{1/2+\delta},X^{1/2+2\delta}].
\]
Fix a smooth \(0\le W\le1\) with compact support in \((1/3,2/3)\)
and \(\int_{\mathbb R}W>0\). We count factorizations
\begin{equation}\label{eq:consecutive}
                 t=am,\qquad t+1=bn,\qquad a,b\in I .
\end{equation}
There is at most one class \(t\bmod ab\) for each coprime \(a,b\).
Its spacing exceeds \(X\), so an estimate for each individual class
has an error larger than its expected contribution. The next
proposition estimates their weighted sum.

\begin{proposition}\label{prop:bilinear}
Suppose \(0\le\alpha_a,\beta_b\le1\) have support in \(I\) and every
\(a\) in the support of \(\alpha\) is even. There is an absolute fixed
\(s>1\) such that, with \(z=X^{\delta/s}\), the sum \(\mathcal S\) of
\(\alpha_a\beta_b W(t/X)\) over \eqref{eq:consecutive} with
\(P^-(mn)>z\) satisfies
\[
 \mathcal S\ \ge\ \frac{X\int W}{2}
 \sum_{\substack{a,b\in I\\(a,b)=1}}\frac{\alpha_a\beta_b}{ab}V_{ab}(z)
 -O_W(X^{0.99}).
\]
For a coprime pair put \(V_{ab}(z)=\prod_{p\le z}(1-g_{ab}(p))\),
where \(g_{ab}(p)=1/p\) if \(p\mid ab\), and \(2/p\) otherwise.
Uniformly on the support \(V_{ab}(z)\gg1/(\log z)^2\).
\end{proposition}

\begin{proof}
An integer \(t\) in \eqref{eq:consecutive} forces \((a,b)=1\) and
\((m,n)=1\). If \(e\) is squarefree and \(e\mid mn\), the unique
assignment for this occurrence is \(e=ru\) with \(r=(e,m)\) and
\(u=(e,n)\). For each assignment set \(A=ar,\ B=bu\). We then require
\[
                 t\equiv0\pmod A,\qquad t\equiv-1\pmod B.
\]
This is soluble precisely when \((A,B)=1\). For fixed \(a,b,e\),
the permitted assignments give disjoint classes modulo \(abe\), each
of relative density \(1/e\) in the original class modulo \(ab\).
At \(p\mid e\) both assignments are possible if \(p\nmid ab\) and
exactly one is possible if \(p\mid ab\).
Thus \(g_{ab}(e)=\prod_{p\mid e}g_{ab}(p)\) is the local proportion
for \(e\mid mn\). On the support \(2\mid a\), so \(g_{ab}(2)=1/2\).
For odd \(p\), compare \(1-2/p\) with \((1-1/p)^2\), whose ratio
is \(1-1/(p-1)^2\). Mertens' product estimate gives the asserted lower
bound for \(V_{ab}\) and, uniformly for \(3/2\le w\le v\le z\),
\begin{equation}\label{eq:axiom}
 \prod_{w<p\le v}(1-g_{ab}(p))^{-1}
 \le (1+C/\log w)(\log v/\log w)^2 .
\end{equation}
The factors at the finitely many small primes are bounded away from
zero, and the relative error in Mertens' product on \((w,v]\) is
\(O(1/\log w)\).

Use the lower divisor weights \(\lambda_e^-\) of
\cite[Theorem 19.1]{Kouk} for the primes up to \(z\), at level
\(D=z^s=X^\delta\). They have absolute value at most one and are
supported on squarefree \(e\le D\) with \(P^+(e)\le z\). For each
\(mn\) their divisor sum is at most \(\ind_{P^-(mn)>z}\).
The same weights work for every pair \(a,b\). By
\eqref{eq:axiom}, \(s\) can be chosen independently of the supports
so that
\begin{equation}\label{eq:common-weights}
 \sum_{e\le D}\lambda_e^- g_{ab}(e)\ge\tfrac12 V_{ab}(z).
\end{equation}
We retain these common weights while summing over the divisors.

Use \(\e_v(y)=\exp(2\pi i y/v)\) and
\(\widehat W(\xi)=\int_{\mathbb R}W(y)e^{-2\pi i\xi y}\,\mathrm dy\).
For \((A,B)=1\) the class of \(t\) modulo \(AB\) is
\(-A\overline A\), where \(\overline A\) denotes the inverse of \(A\bmod B\).
Poisson summation gives its exact contribution
\begin{equation}\label{eq:poisson}
 \frac{X}{AB}\sum_{k\in\Z}
 \widehat W\!\left(\frac{kX}{AB}\right)\e_B(-k\overline A).
\end{equation}
For fixed coprime \(a,b\), the zero frequencies at \(e\) contribute
\[
 \frac{X\int W}{abe}\sum_{\substack{ru=e\\(ar,bu)=1}}1
       =\frac{X\int W}{ab}\,g_{ab}(e).
\]
Summing with the weights in \eqref{eq:common-weights} gives the main term.

It remains to bound the sum of the nonzero frequencies after averaging
over \(a,b\). For \(e\le D\) we have \(X<AB=abe\le X^{1+5\delta}\).
Write \(k_0=X^{10\delta}\). For \(y=X/(AB)\) and any fixed \(\nu>1\),
the tail of \eqref{eq:poisson} is
\(\ll_{\nu,W}(1+k_0y)^{1-\nu}\), by rapid decay. Here \(k_0y\ge X^{5\delta}\).
There are \(O(X^{1+4\delta})\) pairs before local restrictions and
\(\sum_{e\le D}\tau(e)\ll D\log(2D)\) assignments. Choosing \(\nu\)
sufficiently large makes the whole tail \(O_W(X^{-1})\).

Fix \(r,u\) and \(0<|k|\le k_0\). Split \(A,B\) into dyadic intervals
with upper endpoints \(M_1,M_2\) and set \(P=M_1M_2,\ T=M_1+M_2\).
The coefficients in the first variable are \(\alpha_{A/r}\) on
multiples of \(r\), zero elsewhere. In the second variable use
\(\beta_{B/u}\) in the same way. Thus the local restrictions preserve
separate coefficients, with product of Euclidean norms \(O(P^{1/2})\).
The remaining restriction \((A,B)=1\) is the coprimality in the
Kloosterman fraction. On any subrectangle Bettin and Chandee
\cite[Theorem 1, (1.2)]{BC}, with the third sequence supported at
\(1\) and numerator \(-k\ne0\), bound the exponential sum by
\begin{equation}\label{eq:BC}
 \ll_\delta P^{1/2}(1+|k|/P)^{1/2}
 \left(P^{7/20+\delta}T^{1/4}+P^{3/8+\delta}T^{1/8}\right).
\end{equation}
The smooth multiplier \(y\widehat W(ky)\) in \eqref{eq:poisson}
costs \(O_W(1)\) by partial summation in both variables. Indeed
\(y\ll1\) throughout each contributing rectangle. In logarithmic
coordinates its first and mixed derivatives are linear combinations
of \(y(ky)^j\widehat W^{(j)}(ky)\), \(0\le j\le2\). These are
bounded on rectangles with both logarithmic side lengths at most
\(\log 2\).

Here \(X\ll P\ll X^{1+6\delta}\), \(T\ll X^{1/2+3\delta}\) and
\(|k|/P\ll1\). The two exponents of \(X\) in \eqref{eq:BC} are
bounded by
\[
 (17/20+\delta)(1+6\delta)+(1/2+3\delta)/4,\qquad
 (7/8+\delta)(1+6\delta)+(1/2+3\delta)/8.
\]
Both are less than \(0.98\). Summing over \(O(\log^2 X)\) rectangles,
over the frequencies, and over the \(O(D\log(2D))\) assignments
costs \(O_W(X^{0.98+11\delta}\log^3 X)=O_W(X^{0.99})\).
\end{proof}

\section{Practical pairs at an even shift}\label{sec:pairs}
Let \(g=|h|\) for a fixed nonzero even \(h\). In order to use
Proposition~\ref{prop:bilinear} we need two sets of divisors in \(I\)
for which \(ga,gb\) are practical and the coprime pairs have positive
reciprocal mass.

For \(y\ge2\) write \(\D_y\) for the integers \(w\) such that
every prime \(p\mid w\) is at most \(y\) times the product of the
prime powers of \(w\) with prime less than \(p\). In particular
\(1\in\D_y\). This is the factorization description of the
\(y\)-dense integers used in \cite[\S3, before Lemma 3]{PW}.
Let \(H(T,y,L)\) count \(w\le T\) in \(\D_y\) with \(P^-(w)>L\),
and let \(H_j(T,y,L)\) impose in addition \(j\mid w\).
Pomerance and Weingartner \cite[Lemmas 3 and 4]{PW} give
\begin{align}
 H(T,y,L)&\asymp
 \frac{T\log(y/L)}{\log(Ty)\log(2L)}
 &&(T\ge L^4,\ L\ge1,\ y\ge\max(y_0,L+L^{0.535})),\label{eq:dense}\\
 H_j(T,y,L)&\ll \ind_{j\in\D_y}
       +\frac{T\log(jy)}{j\log(Ty)\log(2L)}
 &&(T,L\ge1,\ y\ge2L,\ j\in\N).\label{eq:dense-j}
\end{align}
We use the estimates uniformly in \(T,y,L,j\) over their stated
ranges, with \(y_0\) absolute. The convention in \cite[\S1]{PW}
allows dependence on the fixed defining function \(\theta\).
For practical numbers that function is \(\theta(n)=1+\sigma(n)\).

\begin{lemma}\label{lem:marks}
For fixed positive even \(g\), there are sets \(\mathcal A,\mathcal C
\subset I\) such that every \(a\in\mathcal A\) is even, every
\(ga,gb\) with \(a\in\mathcal A,\ b\in\mathcal C\) is practical,
and, for all sufficiently large \(X\),
\[
 \sum_{\substack{a\in\mathcal A,\ b\in\mathcal C\\(a,b)=1}}
                     \frac{1}{ab}\gg_g 1 .
\]
\end{lemma}
\begin{proof}
Take an integer \(L\ge\max(5,P^+(g))\), to be chosen sufficiently large.
Choose fixed \(c_1=2^j,\ c_2=3^k\), with \(j,k\ge1\), so that
\(R_i=gc_i\ge L^2\) is practical for each \(i\). For \(c_1\) a
large power of \(2\) gives a prefix whose divisor sum admits every
remaining prime of \(g\). For \(c_2\), the even integer \(g\) supplies
a power of \(2\) after which \(3\) is admissible. Increase \(k\) so
that this extended prefix admits the remaining primes. Condition
\eqref{eq:criterion} proves practicality in both cases.

Take \(a=c_1w_1,\ b=c_2w_2\) in \(I\) with
\(P^-(w_i)>L,\ w_i\in\D_{R_i}\). Then \(R_iw_i\) is practical.
Indeed the next prime of \(w_i\) is at most \(R_i\) times its
preceding prefix, and all primes of \(R_i\) are at most \(L\).
Apply Lemma~\ref{lem:closure} successively. Since the fixed \(c_i\)
are coprime and the \(w_i\) are free of primes up to \(L\), it suffices
to discard those pairs for which \(w_1,w_2\) have a common prime.

Let \(U_i=X^{1/2+\delta}/c_i,\ V_i=X^{1/2+2\delta}/c_i\). Denote
the sum of \(1/w_i\) before this discard by \(F_i\), and the same
sum restricted to \(j\mid w_i\) by \(F_i(j)\). Partial summation
of \eqref{eq:dense} gives
\begin{equation}\label{eq:harmonic}
 F_i\asymp\delta\,\frac{\log(R_i/L)}{\log(2L)} .
\end{equation}
In fact \(\int_{U_i}^{V_i}\mathrm dv/(v\log(vR_i))\) tends to
\(\log((1/2+2\delta)/(1/2+\delta))\asymp\delta\). The two endpoint
terms are \(O(\log(R_i/L)/(\log(2L)\log X))\). Here \(X\) is taken
sufficiently large after fixing \(L,c_1,c_2\). From \eqref{eq:dense-j}
and upper partial summation we similarly have, uniformly in \(j\),
\begin{equation}\label{eq:harmonic-j}
 F_i(j)\ll \frac{\ind_{j\in\D_{R_i}}}{U_i}
       + F_i\,\frac{\log(jR_i)}{j\log(R_i/L)} .
\end{equation}
For \(j=p\) prime the indicator occurs only when \(p\le R_i\).
These finitely many indicator terms contribute \(o(F_1F_2)\) as
\(X\) grows with the seeds fixed. Since \(R_i\ge L^2\),
\(\log(R_i/L)\ge\frac12\log R_i\). The relative loss from
the common primes is therefore
\[
 \frac{\sum_{p>L}F_1(p)F_2(p)}{F_1F_2}
 \ll \sum_{p>L}\frac{(1+\log p/\log L)^2}{p^2}+o(1)
 \ll L^{-1}+o(1).
\]
The last bound follows by summing over all integers greater than \(L\)
and comparing with an integral. Uniformity in \eqref{eq:dense}
and \eqref{eq:dense-j} makes the coefficient of \(L^{-1}\) independent
of the seeds. Choose \(L\) large enough and then \(X\) large enough
to leave at least half of \(F_1F_2\). Division by \(c_1c_2\) proves
the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Put \(X=x/g\) and apply Proposition~\ref{prop:bilinear} with the
indicator functions from Lemma~\ref{lem:marks}. Since
\(V_{ab}(z)\gg1/(\log z)^2\), we get
\(\gg_h X/(\log X)^2\) weighted occurrences of \eqref{eq:consecutive}
with \(P^-(mn)>X^{\delta/s}\). Each weight is at most one. Both \(m<a\)
and \(n<b\) for large \(X\), because \(a,b>X^{1/2+\delta}\) and
\(t,t+1\le X\). Lemma~\ref{lem:closure} shows that \(gt=gam\)
and \(g(t+1)=gbn\) are practical.

For fixed \(t\), its part composed of primes bigger than \(z\) has
at most \(2s/\delta\) prime factors counted with multiplicity. There
are at most \(2^{2s/\delta}\) possibilities for \(m\), each determining
\(a\). The same bound applies to \(n\mid t+1\). Dividing the marked
count by \(2^{4s/\delta}\) gives \(\gg_h x/(\log x)^2\) distinct pairs.
The support of \(W\) puts both numbers in \((x/3,3x/4)\) for large
\(x\). Their order is reversed for \(h<0\). The matching upper bound
is \cite[Corollary 3]{PW}.
\end{proof}

\section{A practical number plus a squarefree number}\label{sec:sun}
Given \(N\), we shall use practical summands \(db\) with a single
squarefree practical \(d\) near \(\sqrt{N/2}\). The factors \(2\)
and \(3\) of \(d\) allow the restrictions at the two smallest
prime squares to be counted exactly.

\subsection{Moduli on every scale}
Start with \(s_0=6,\ p_0=11\). Define \(s_{j+1}=s_jp_j\), taking
\(p_j\) for \(j\ge1\) to be the least prime exceeding \(s_j\).
Form the set \(\mathcal L\) from the blocks
\begin{equation}\label{eq:ladder}
 \{s_j\}\ \cup\ \{s_jq:5\le q\le p_j,\ q\text{ prime},\ q\nmid s_j\}
 \qquad (j\ge0).
\end{equation}

\begin{lemma}\label{lem:ladder}
Every \(d\in\mathcal L\) is squarefree, practical and divisible by \(6\).
Consecutive distinct members have ratio at most \(5\), and
\[
 \frac{\varphi(d)}{d}>\frac{23}{100},\qquad
 2^{\omega(d)}\le\frac{8\log d}{\log6},
\]
where \(\omega(d)\) counts distinct prime factors.
\end{lemma}
\begin{proof}
Bertrand's postulate gives \(s_j<p_j<2s_j\), also true for the
specified \(p_0\). The first block starts at the squarefree practical
number \(6\), each block ends at \(s_{j+1}\), and
Lemma~\ref{lem:closure} proves the assertions about its members.

The first multiplier after \(1\) is \(5\). If \(q<p_j\) is a
multiplier and \(p_j\le4q\), the final multiplier gives a successor
at most \(4q\). Otherwise Bertrand's postulate gives two distinct
primes, one in \((q,2q)\), one in \((2q,4q)\). At most one of them
divides \(s_j\), since the previously selected primes satisfy
\(p_{i+1}>s_{i+1}=s_ip_i\ge6p_i\). This proves the gap bound.

We have \(s_1=66\), \(s_{j+1}>s_j^2\), and
\(\sum_{j\ge1}p_j^{-1}\le\sum_{k\ge1}66^{-k}=1/65\). In addition
to the factors \(2,3,11\) and some \(p_j\) with \(j\ge1\), a modulus
can have one extra prime factor \(q\ge5\). Consequently
\[
 \frac{\varphi(d)}{d}\ \ge\
 \frac13\frac45\frac{10}{11}\left(1-\frac1{65}\right)>\frac{23}{100}.
\]
In block \(j\) we have \(d\ge6^{2^j}\) and \(\omega(d)\le j+3\),
which gives the second inequality.
\end{proof}

\subsection{Counting survivors}
Fix \(d\in\mathcal L\) and put
\(B=\min(2d,\lfloor(N-1)/d\rfloor)\). For \(1\le b\le B\),
Lemma~\ref{lem:closure} gives a practical \(db\), and \(N-db\)
is positive. If \(q\mid d\) and \(q\nmid N\), then \(q\nmid N-db\).
If \(q\mid(d,N)\), exactly one class of \(b\bmod q\) yields
\(q^2\mid N-db\), since \(d/q\) is a unit modulo \(q\).
Set \(\rho=\prod_{q\mid(d,N)}(1-1/q)\). By inclusion--exclusion the
number remaining after these tests differs from \(\rho B\) by at most
\(2^{\omega(d)}\). If \(p\nmid d\), the same count restricted to one
class modulo \(p^2\) differs from \(\rho B/p^2\) by at most
\(2^{\omega(d)}\). In each inclusion--exclusion term the Chinese
remainder theorem gives one class, whose count differs from its
length divided by its modulus by at most one.

The primes \(2,3\) divide \(d\). For each of \(p=5,7,11,13,17,19\)
with \(p\nmid d\), apply the progression bound to the one class
where \(p^2\mid N-db\). The sum of their reciprocal squares is
less than \(81/1000\). For \(19<p\le Y=\sqrt N,\ p\nmid d\), at most
\(B/p^2+1\) choices of \(b\) are lost. The sum of the reciprocal
squares of all odd integers above \(19\) is less than \(1/40\), by
summing \(1/(2k+1)^2<1/(2k(2k+2))\) for \(k\ge10\).
Larger primes cannot have their squares dividing \(N-db\).
Since \(\rho\ge\varphi(d)/d\) and different \(b\)'s give different
practical summands, the result is
\begin{equation}\label{eq:survivors}
 R(N)\ge B\left(\frac{919}{1000}\frac{\varphi(d)}d-\frac1{40}\right)
                    -7\cdot2^{\omega(d)}-\pi(Y).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sun}]
Suppose first that \(N\ge10^{12}\). Take consecutive members
\(d_-,d_+\) of \(\mathcal L\) on either side of \(\sqrt{(N-1)/2}\),
allowing equality at an endpoint. Choose the member giving the
larger \(B\). The continuous candidates \(2d_-\) and \((N-1)/d_+\)
have product at least \(2(N-1)/5\). Flooring can cost at most one, so
\[
 B\ge\sqrt{2(N-1)/5}-1>0.63Y,\qquad d\le(N-1)/B<2Y .
\]
By Lemma~\ref{lem:ladder} the coefficient of \(B\) in
\eqref{eq:survivors} exceeds \(0.186\). Rosser and Schoenfeld
\cite[Corollary 1, (3.6)]{RS} give \(\pi(Y)<1.25506Y/\log Y<0.091Y\)
for \(Y\ge10^6\). Also \(7\cdot2^{\omega(d)}\le56\log(2Y)/\log6<0.001Y\),
since \(\log(2Y)/Y\) decreases on this interval. Thus
\(R(N)>(0.63\cdot0.186-0.091-0.001)Y>Y/50\).
For \(2\le N<10^{12}\) the two finite certificates in
Appendix~\ref{sec:finite} give \(R(N)\ge1\).
\end{proof}

\appendix
\section{Finite certificates for the squarefree sum}\label{sec:finite}
The ancillary file \texttt{verify\_squarefree.py} reproduces both
certificates with the standard library of Python~3.8 or later. From its
directory run
\begin{center}
 \texttt{python3 -I -B verify\_squarefree.py}
\end{center}
All sieves, bounds and endpoint tests in the file use integer or
rational arithmetic.

\paragraph{Targets below \(4096^2\).}
Let \(M=4096^2-1\). In an array indexed by \(0,\ldots,M\), start
with the positive indices present and cross out all multiples of
\(k^2\) for \(2\le k\le\lfloor\sqrt M\rfloor=4095\). The surviving
indices are precisely the positive squarefree integers up to \(M\).
Translate their indicator by each of the following practical numbers,
whose factorizations are tested using \eqref{eq:criterion},
\[
 \begin{gathered}
 1,\ 2,\ 4,\ 6,\ 8,\ 12,\ 16,\ 18,\ 20,\ 24,\ 28,\\
 30,\ 32,\ 36,\ 40,\ 42,\ 48,\ 54,\ 56,\ 60,\ 64,\ 66 .
 \end{gathered}
\]
The union contains all \(16{,}777{,}214\) integers from \(2\) through
\(16{,}777{,}215\). The script stores one flag in the low bit of each
byte, so a left shift of \(8d\) bits translates by \(d\) indices.

\paragraph{Targets from \(4096^2\) to \(10^{12}-1\).}
Split the possible integer roots \(\lfloor\sqrt N\rfloor\) into blocks
\([l,h]\). Begin at \(l=4096\), take
\(h=\min(999999,l+\lfloor l/100\rfloor)\), and start the next block
at \(h+1\). Within a block \(N\ge l^2\) and \(\pi(\sqrt N)\le\pi(h)\),
also at \(N=(h+1)^2-1\). Generate all members of \(\mathcal L\) up to
\(2\cdot10^6\) by \eqref{eq:ladder}, and compute \(\pi(h)\) by
Eratosthenes' sieve. For each \(d\) use the following integer lower
bound from \eqref{eq:survivors},
\[
 \left\lfloor\frac{919\varphi(d)-25d}{1000d}
       \min\!\left(2d,\left\lfloor\frac{l^2-1}{d}\right\rfloor\right)
 \right\rfloor-7\cdot2^{\omega(d)}-\pi(h).
\]
The coefficient is positive by Lemma~\ref{lem:ladder}. There are
\(103\) moduli and \(552\) blocks. The maximum over the moduli is
positive in every block. Its smallest value is \(200\), attained on
the block \([16168,16329]\) with \(d=4422\). The last block ends at
\(999999\), immediately below the analytic range.

\end{document}